\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,xcolor,hyperref,bookmark}
\definecolor{linkblue}{RGB}{24,65,112}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
 urlcolor=linkblue,pdftitle={A short proof of the Weil conjecture},
 pdfauthor={Antoine-Auguste Le Blanc},
 pdfsubject={Weil conjecture: quadratic auxiliary equations and ene amplification}}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\Aff}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qell}{\mathbb Q_\ell}
\newcommand{\Qbarl}{\overline{\mathbb Q}_\ell}
\newcommand{\ene}{\star}

\newcommand{\R}{\mathrm R}
\newcommand{\D}{\mathbb D}
\DeclareMathOperator{\Tr}{Tr}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\makeatletter
\renewcommand{\@settitle}{\begin{center}%
  \fontsize{18}{22}\selectfont\bfseries\@title\par
  \end{center}}
\makeatother

\title{A short proof of the Weil conjecture}
\author{Antoine-Auguste Le Blanc}
\thanks{Email: \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}.}
\thanks{Cryptographic Author ID: \texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}.}
\date{26 December 2026}

\begin{document}
\begin{abstract}
We give a short proof of the Weil conjecture for smooth projective
varieties, also called Weil's Riemann hypothesis over finite fields.
The proof uses quadratic auxiliary equations, a finite-field Fourier
estimate, and e\~ne amplification.
An e\~ne square converts trace bounds into spectral bounds.
Cohomological concentration gives the affine middle-degree bound;
hyperplane induction and duality give projective purity.
Weight separation then yields integral cohomological factors
and independence of $\ell$.
\end{abstract}
\maketitle

\section{The Weil conjecture and the affine estimate}

Let $q$ be a prime power, let $\ell\nmid q$, and normalize Frobenius
to act by $q$ on $\Qell(-1)$. Cohomology is taken over
$\overline{\FF}_q$. For smooth projective $X/\FF_q$ of pure dimension
$d$, write
\[
 H^i(X)=H^i(X_{\overline{\FF}_q},\Qell),\qquad
 P_i(X,T)=\det(1-TF\mid H^i(X)).
\]
Initially $P_i\in\Qell[T]$. The following theorem is due to
Deligne \cite[Theorem~1.6 and Lemma~1.7]{Deligne}.

\begin{theorem}[Weil conjecture]\label{thm:rh}
Let $X/\FF_q$ be smooth projective of pure dimension $d$.
Every reciprocal root $\alpha$ of $P_i(X,T)$ is algebraic over
$\QQ$, and every embedding $\sigma:\QQ(\alpha)\hookrightarrow\CC$
satisfies
\begin{equation}\label{eq:RH}
 |\sigma(\alpha)|=q^{i/2}.
\end{equation}
\end{theorem}

Fix an abstract embedding $\iota:\Qbarl\hookrightarrow\CC$; all
absolute values in Sections~2--5 use $\iota$. We first prove the
modulus assertion without assuming algebraicity over $\QQ$.
The essential estimate is the following.

\begin{theorem}[Affine middle degree]\label{thm:affine}
Let $X/\FF_q$ be smooth affine of pure dimension $d$.
Every eigenvalue on $H_c^d(X,\Qell)$ has modulus at most $q^{d/2}$.
\end{theorem}

We use affine vanishing, relative purity, compact supports,
cohomological K\"unneth, duality, and the trace formula as in
\cite[Sections~15--18, 22, 24, and~29]{Milne}.
For direct-image K\"unneth and generic base change we follow
\cite[Appendix~A.1--A.3]{Katz}; Section~3 reproduces Deligne's
hyperplane product argument from that appendix.
These inputs do not use Frobenius weight bounds.
Concentration prevents cancellation between cohomological degrees,
so e\~ne amplification yields the affine estimate and projective purity.
Section~6 establishes algebraicity and deduces integral factors
and independence of $\ell$.
Finite extension is allowed: replacing $q$ and an eigenvalue
$\alpha$ by $q^a$ and $\alpha^a$ preserves the bounds.

\section{E\~ne squares, powers, and the Fourier estimate}

Following P\'erez-Marco
\cite[Definition~2.2 and Proposition~2.3]{PerezMarcoEne},
we use the e\~ne convention
\begin{equation}\label{eq:ene}
 \prod_i(1-a_iT)\ene\prod_j(1-b_jT)=\prod_{i,j}(1-a_ib_jT),
 \qquad -\frac{TP'(T)}{P(T)}=\sum_{m\ge1}w_m(P)T^m.
\end{equation}
For $P_A(T)=\det(1-TA)$,
\begin{equation}\label{eq:tensors}
 P_{A\otimes B}=P_A\ene P_B,\qquad
 w_m(P_A)=\Tr(A^m),\qquad w_m(P\ene Q)=w_m(P)w_m(Q).
\end{equation}
The tensor identity is given in \cite[Theorem~7.1]{PerezMarcoEne}.
These formulas require no semisimplicity. Put
$\rho(P)=\max_i|a_i|$, with $\rho(1)=0$. Then
\begin{equation}\label{eq:rho}
 \rho(P^{\ene n})=\rho(P)^n.
\end{equation}
The e\~ne convention realizes the big Witt ring; see
\cite{Almkvist,BarskyPerezMarcoRamis}. Amplification by Cartesian
powers already appears in \cite[Section~7.3]{Deligne}.

\begin{lemma}[Traces and spectrum]\label{lem:spectrum}
If $|\Tr(A^m)|\le C R^m$ for all $m\ge1$, with $R>0$ and
$C$ independent of $m$, then $\rho(P_A)\le R$.
If $P^{\ene n}\mid Q_n$ for arbitrarily large $n$ and
$\rho(Q_n)\le q^{na+b}$ with fixed $a,b$, then $\rho(P)\le q^a$.
\end{lemma}
\begin{proof}
Put $P=P_A$ and $\rho=\rho(P)$. If $\rho=0$, the first
assertion is immediate. Otherwise, write $m_\alpha$ for the
multiplicity of each distinct eigenvalue $\alpha$. Coefficientwise
conjugation in $\CC$ gives the e\~ne square
\begin{equation}\label{eq:ene-square}
 w_k(P\ene\overline P)=|w_k(P)|^2=|\Tr(A^k)|^2.
\end{equation}
Expanding the square and averaging finite geometric series yields
\begin{equation}\label{eq:mean-square}
 \lim_{N\to\infty}\frac1N\sum_{k=1}^N
 \rho^{-2k}|\Tr(A^k)|^2
 =\sum_{|\alpha|=\rho}m_\alpha^2>0.
\end{equation}
Indeed, the average of $(\alpha\overline\beta/\rho^2)^k$
tends to zero unless $\alpha=\beta$ and $|\alpha|=\rho$,
when it equals one. If $\rho>R$, the trace bound makes the
left side of \eqref{eq:mean-square} zero, a contradiction.
The amplification assertion follows by taking $n$th roots of
$\rho(P)^n\le\rho(Q_n)\le q^{na+b}$.
\end{proof}

The lemma concerns an actual endomorphism. For a complex,
alternating traces may cancel: equal eigenvalues in two adjacent
degrees contribute zero to every ghost component. Section~3
removes this cancellation by concentrating the relevant complex
in one degree.

\begin{lemma}[Fourier chain]\label{lem:chain}
Let $K$ have $Q$ elements, let $V=K^d$, and let $\psi$ be a
nontrivial additive character of $K$. For arbitrary
$a_1,\ldots,a_n:V\to\CC$, with $n\ge2$,
\begin{equation}\label{eq:chain}
 \left|\sum_{u_1,\ldots,u_n\in V}\prod_{j=1}^n a_j(u_j)
 \psi\!\left(\sum_{j<n}u_j\cdot u_{j+1}\right)\right|
 \le Q^{d(n+1)/2}\prod_{j=1}^n\|a_j\|_\infty.
\end{equation}
\end{lemma}
\begin{proof}
For counting measure, put
$(\mathcal Ff)(v)=\sum_u f(u)\psi(u\cdot v)$ and $M_af=af$.
Orthogonality gives $\mathcal F^*\mathcal F=Q^d I$; hence
$\|\mathcal F\|_{2\to2}=Q^{d/2}$ and
$\|M_a\|_{2\to2}\le\|a\|_\infty$.
The sum is the bilinear pairing of $a_n$ with
\[
 \mathcal F M_{a_{n-1}}\mathcal F\cdots M_{a_2}\mathcal F a_1.
\]
Cauchy--Schwarz gives the bound
$Q^{d(n-1)/2}\|a_1\|_2\|a_n\|_2
\prod_{j=2}^{n-1}\|a_j\|_\infty$.
At the endpoints use $\|a\|_2\le Q^{d/2}\|a\|_\infty$.
\end{proof}

\section{Concentration with constant coefficients}\label{sec:geometry}

\begin{lemma}\label{lem:concentration}
Let $S$ be smooth affine of pure dimension $D\ge1$ over an
algebraically closed field of characteristic different from $\ell$,
and fix a locally closed immersion $f:S\hookrightarrow\PP^N$.
For a hyperplane $H$ in a nonempty open subset of the dual space,
$Y=f^{-1}H$ is smooth. Write $i:Y\hookrightarrow S$,
$j:S\setminus Y\hookrightarrow S$, and
\[
 B^a=H_c^a(S,\R j_*\Qell).
\]
Then $B^a=0$ for $a\ne D$, and
\begin{equation}\label{eq:injection}
 H_c^D(S,\Qell)\hookrightarrow B^D.
\end{equation}
The injection is Frobenius equivariant when the data descend to a finite field.
\end{lemma}
\begin{proof}
For smooth affine $Z$ of pure dimension $s$, Artin vanishing
and duality give $H_c^a(Z,\Qell)=0$ for $a<s$.
For any smooth divisor $Y\subset S$, relative purity supplies
\begin{equation}\label{eq:purity-triangle}
 i_*\Qell(-1)[-2]\longrightarrow\Qell
 \longrightarrow\R j_*\Qell.
\end{equation}
The long exact sequence immediately gives $B^a=0$ for $a<D$
and \eqref{eq:injection}. Thus only vanishing above $D$ requires
a general hyperplane.

Put $P=\PP^N$, $A=P\setminus H$, $b:A\hookrightarrow P$,
and $g:S\setminus Y\to A$. We prove the exchange identity
\begin{equation}\label{eq:sheaf-exchange}
 \R f_!\R j_*\Qell
 \simeq \R b_*\R g_!\Qell
\end{equation}
for general $H$. Work first over $P^\vee$. On the chart $x_0\ne0$,
the change of dual coordinates
\[
 (a_0,a_1,\ldots,a_N)\longmapsto
 \left(a_0+\sum_{k=1}^N(x_k/x_0)a_k,\ a_1,\ldots,a_N\right)
\]
makes the universal incidence complement a product with
$\{a_0\ne0\}\subset P^\vee$. Writing
$\beta:\{a_0\ne0\}\hookrightarrow P^\vee$, the K\"unneth
formulas identify both sides of the universal exchange map with
\[
 (\R f_!\Qell)\boxtimes\R\beta_*\Qell,
\]
locally on $P$, with the exchange map identified with the identity.
Intersecting the generic base-change opens for the ordinary
direct images, and using base change for proper-support direct
images, specializes this identity to \eqref{eq:sheaf-exchange}.
Equivalently, this is the Verdier-dual form of
\cite[Lemma~A.3]{Katz}, applied with
$K=\D_S\Qell=\Qell(D)[2D]$.

Since $P$ is proper, applying $\R\Gamma(P,-)$ gives
\begin{equation}\label{eq:exchange}
 \R\Gamma_c(S,\R j_*\Qell)
 \simeq\R\Gamma(A,\R g_!\Qell).
\end{equation}
The map $g$ is quasi-finite, so $\R g_!=g_!$. The constructible
sheaf $g_!\Qell$ has support closure of dimension at most
$D$ in $A$. This closure is affine; Artin vanishing
\cite[Theorem~15.1]{Milne} gives $B^a=0$ for $a>D$.

Finally, if $D<N$, hyperplanes containing the embedded tangent
$D$-plane at $s\in S$ form $\PP^{N-D-1}$; their incidence over
$S$ has dimension $N-1$. Outside its image closure in $P^\vee$,
the hyperplane equation has nonzero differential along $Y$.
If $D=N$, no hyperplane is tangent. Intersect this smoothness
open with the exchange open. Naturality makes the maps
Frobenius equivariant.
\end{proof}

\section{A quadratic auxiliary equation}

\begin{lemma}[Finite coordinates]\label{lem:normalization}
Let $X/\FF_q$ be a nonempty affine variety of dimension $d$,
with a closed immersion $\eta:X\hookrightarrow\Aff^N$.
After a finite extension, a linear projection of $\Aff^N$
restricts to a finite morphism $\pi:X\to\Aff^d$.
An integer $M$ bounds the number of geometric points in every fiber.
\end{lemma}
\begin{proof}
Work over $k=\overline{\FF}_q$ and write
$\mathcal O(X_k)=k[x_1,\ldots,x_N]$ using the coordinates of
$\eta$. If the generators satisfy a nonzero relation $F(x)=0$,
let $F_e$ be its highest homogeneous part. Since $k$ is infinite,
choose $c_i\in k$
with $F_e(c_1,\ldots,c_{N-1},1)\ne0$, and put
$y_i=x_i-c_ix_N$. The polynomial
\[
 F(Y_1+c_1T,\ldots,Y_{N-1}+c_{N-1}T,T)
\]
has nonzero scalar leading coefficient in $T$. Rescaling makes
it monic, so $\mathcal O(X_k)$ is finite over
$k[y_1,\ldots,y_{N-1}]$. Iteration gives a polynomial
subalgebra $k[t_1,\ldots,t_d]$ over which $\mathcal O(X_k)$
is finite; integral extensions preserve dimension.
Each $t_i$ is a linear combination of the original coordinates.

The finitely many coefficients and monic relations descend to
one finite extension. Over that field, choose $M$ module
generators over the polynomial subalgebra. Every geometric
fiber algebra has dimension at most $M$, hence at most $M$
geometric points.
\end{proof}

Let $X$ be as in Theorem~\ref{thm:affine}, with $d\ge1$.
Choose a closed immersion $\eta:X\hookrightarrow\Aff^N$
and the finite projection of Lemma~\ref{lem:normalization}.
After a linear change of ambient coordinates, write
$\eta=(\eta_1,\ldots,\eta_N)$ and
$\pi=(\eta_1,\ldots,\eta_d)$.
For $n\ge2$, put $S=X^n$, $D=nd$, $z_j=\eta(x_j)$, and
\[
 C_n=\sum_{j<n}\pi(x_j)\cdot\pi(x_{j+1})
 =\sum_{j<n}\sum_{a=1}^d z_{j,a}z_{j+1,a}.
\]
Use the closed graph embedding
\begin{equation}\label{eq:graph}
 S\hookrightarrow\Aff^{Nn+1},\qquad
 (x_j)\longmapsto\bigl(z_1,\ldots,z_n,C_n\bigr).
\end{equation}
A hyperplane with nonzero last coefficient pulls back to
\begin{equation}\label{eq:auxiliary}
 Y_n=\{P_n=0\},\qquad
 P_n=C_n+\sum_{j=1}^n L_j(z_j)+c,
\end{equation}
with linear forms $L_j$. Thus $P_n$ has ambient degree at most
two. Its parameters form an open chart of the full hyperplane
space, which meets the open set in Lemma~\ref{lem:concentration}.
Choose a point over a finite extension $\FF_{q_n}/\FF_q$
containing the coordinate field, and fix this choice for each $n$.

With $j_n:S\setminus Y_n\hookrightarrow S$, put
$V_n=H_c^{nd}(S,\R j_{n*}\Qell)$.
Concentration and K\"unneth give
\begin{equation}\label{eq:tensor-injection}
 H_c^d(X,\Qell)^{\otimes n}
 \simeq H_c^{nd}(X^n,\Qell)
 \hookrightarrow V_n.
\end{equation}
The isomorphism follows because each factor has compact cohomology
zero below degree $d$.

\begin{proposition}\label{prop:trace}
For every $m\ge1$, with $Q=q_n^m$,
\begin{equation}\label{eq:trace-bound}
 |\iota\Tr(F_{q_n}^{m}\mid V_n)|
 \le M^n Q^{(nd+d+2)/2}.
\end{equation}
\end{proposition}
\begin{proof}
Taking alternating traces in \eqref{eq:purity-triangle}, using
\cite[Theorem~29.8]{Milne} on $S$ and $Y_n$, and applying
concentration gives
\begin{equation}\label{eq:relative-trace}
 (-1)^{nd}\iota\Tr(F_{q_n}^{m}\mid V_n)
 =\#X(\FF_Q)^n-Q\,\#Y_n(\FF_Q).
\end{equation}
The even shift $[-2]$ leaves the alternating trace unchanged,
and the twist $(-1)$ contributes $Q$. For a nontrivial additive
character $\psi$ of $\FF_Q$, orthogonality gives
$Q1_{P_n(x)=0}=\sum_{h\in\FF_Q}\psi(hP_n(x))$.
Thus \eqref{eq:relative-trace} equals
\begin{equation}\label{eq:character-sum}
 -\sum_{h\in\FF_Q^\times}\ 
 \sum_{x\in X^n(\FF_Q)}\psi(hP_n(x)).
\end{equation}
For fixed $h\ne0$ define
\[
 a_{j,h}(u)=\sum_{\substack{x\in X(\FF_Q)\\\pi(x)=u}}
 \psi(hL_j(\eta(x))),\qquad u\in\FF_Q^d.
\]
Then $\|a_{j,h}\|_\infty\le M$. Grouping by the
fibers of $\pi$ rewrites the inner sum as
\[
 \psi(hc)\sum_{u_1,\ldots,u_n\in\FF_Q^d}
 \prod_j a_{j,h}(u_j)
 \psi\!\left(h\sum_{j<n}u_j\cdot u_{j+1}\right).
\]
Lemma~\ref{lem:chain}, applied to $v\mapsto\psi(hv)$, bounds
its modulus by $M^nQ^{d(n+1)/2}$.
Sum over the $Q-1\le Q$ choices of $h$.
\end{proof}

\section{Amplification and projective purity}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
For $d=0$, Frobenius permutes the geometric points and its
eigenvalues are roots of unity. For $d\ge1$, write
\[
 P_{d,n}(T)=\det(1-TF_{q_n}\mid H_c^d(X,\Qell)),
 \qquad Q_n(T)=\det(1-TF_{q_n}\mid V_n).
\]
Equations~\eqref{eq:tensor-injection} and \eqref{eq:trace-bound},
with Lemma~\ref{lem:spectrum}, yield
\begin{equation}\label{eq:amplification}
 P_{d,n}^{\ene n}\mid Q_n,
 \qquad \rho(Q_n)\le q_n^{(nd+d+2)/2}.
\end{equation}
If $q_n=q^{a_n}$ and $\alpha$ occurs on $H_c^d(X,\Qell)$,
then $\alpha^{a_n n}$ occurs on $V_n$. Hence
\[
 |\iota(\alpha)|\le q^{d/2+(d+2)/(2n)}.
\]
Let $n\to\infty$. The constant $M^n$ is independent of $m$
and disappears in the trace-to-spectrum lemma; $a_n$ cancels on
taking the $(a_n n)$th root. No uniformity in $n$ is required.
\end{proof}

\begin{proposition}[Projective purity]\label{prop:projective-purity}
Let $X/\FF_q$ be smooth projective of pure dimension $d$.
For every abstract embedding $\iota:\Qbarl\hookrightarrow\CC$,
every eigenvalue $\alpha$ on $H^i(X)$ satisfies
$|\iota(\alpha)|=q^{i/2}$.
\end{proposition}
\begin{proof}
Induct on $d$, allowing disconnected varieties. Dimension zero
is immediate. For $d>0$, choose a nonempty smooth hyperplane
section $Y\subset X$ of pure dimension $d-1$ after a finite
extension, by the tangent-incidence count in
Section~\ref{sec:geometry}. Its complement $U$ is
smooth affine of dimension $d$. For $i<d$, compact affine
vanishing and localization give
\[
 H^i(X)\hookrightarrow H^i(Y).
\]
Induction proves purity in these degrees. In degree $d$, use
\[
 H_c^d(U)\longrightarrow H^d(X)\longrightarrow H^d(Y).
\]
Theorem~\ref{thm:affine} bounds eigenvalues of the first term
by $q^{d/2}$; induction gives the same bound for the last term.
The middle term is an extension of a subspace of $H^d(Y)$ by a
quotient of $H_c^d(U)$, so the bound follows.

Poincar\'e duality pairs an eigenvalue $\alpha$ in degree $i$
with $q^d/\alpha$ in degree $2d-i$. In the middle degree,
\[
 q^d/|\iota(\alpha)|\le q^{d/2},
\]
which gives equality. For $i>d$, duality transfers purity from
degree $2d-i<d$. The assertions descend from the finite extension
by taking roots.
\end{proof}

\section{Integral factors and independence of \texorpdfstring{$\ell$}{ell}}
\label{sec:integral-factors}

\begin{proof}[Completion of Theorem~\ref{thm:rh} and integral factors]
The trace formula and the closed-point Euler product give
\begin{equation}\label{eq:zeta}
 Z_X(T)=\prod_{x\in|X|}(1-T^{\deg x})^{-1}
 =\prod_{i=0}^{2d}P_i(X,T)^{(-1)^{i+1}},
\end{equation}
where $|X|$ denotes the set of closed points.
Thus $Z_X\in\Qell(T)\cap(1+T\ZZ[[T]])$.
Rational-series descent and integrality
\cite[Lemma~27.9 and Proposition~27.11]{Milne} give its reduced
form $Z_X=A/B$, with $A,B\in1+T\ZZ[T]$, coprime also over $\Qell$.
Proposition~\ref{prop:projective-purity} separates the
cohomological degrees by reciprocal-root modulus. Hence no
factors cancel in \eqref{eq:zeta}, and
\[
 A=\prod_{i\text{ odd}}P_i(X,T),\qquad
 B=\prod_{i\text{ even}}P_i(X,T).
\]
Every eigenvalue is an algebraic integer: the reversed polynomial
of $AB$ is monic over $\ZZ$. Each embedding of its number field
extends to an abstract embedding of $\Qbarl$
into $\CC$. Proposition~\ref{prop:projective-purity} therefore
gives \eqref{eq:RH} for every conjugate, completing
Theorem~\ref{thm:rh}.
The factor of $AB$ with reciprocal-root modulus $q^{i/2}$ is
Galois stable and equals $P_i$. Hence $P_i\in\QQ[T]$; its
coefficients are algebraic integers, so $P_i\in\ZZ[T]$.
This characterization in terms of $Z_X$ is independent of $\ell$.
\end{proof}

\section{Classical machinery avoided}

Compared with Deligne's original route \cite[Sections~3--7]{Deligne},
the proof avoids Lefschetz pencils and blow-ups of their axes;
singular-fiber analysis, vanishing cycles and Picard--Lefschetz formulas;
tame fundamental-group comparisons and ramification arguments;
irreducibility and symplectic openness of monodromy
(Kazhdan--Margulis); and symplectic invariant theory.
It also avoids positivity and pole comparisons for auxiliary
tensor-power Euler products, rationality of the varying vanishing-cycle
quotient's local factors and its Chebotarev argument, and the pencil's
Leray calculation. A general hyperplane of the quadratic graph embedding
replaces the pencil; concentration and finite Plancherel supply the estimate.

Compared with Laumon's Fourier proof
\cite[Sections~4.2--4.4]{Laumon}, the argument avoids the
Fourier--Deligne transform on perverse complexes, its lissity and
irreducibility results, local Fourier transforms and stationary-phase
calculations, and the associated purity criterion and local-monodromy
weight lemmas. Here Fourier analysis acts on functions on the finite
set $\FF_Q^d$, using only $\mathcal F^*\mathcal F=Q^d I$.

For curves, the construction avoids the high-multiplicity auxiliary
functions, pole budgets, Riemann--Roch dimension counts and
Frobenius-power independence argument of \cite[Sections~I--II]{Bombieri},
as well as the auxiliary normal covering and Galois averaging of
\cite[Section~III]{Bombieri}. The lower spectral bound follows from
Poincar\'e duality. The alternative Jacobian and correspondence route
recalled in \cite[Section~I]{Bombieri} is also absent.
Bombieri's presentation already avoids derivatives; their removal
is not an additional simplification over his proof.

The e\~ne square converts the coarse trace estimate into a spectral
bound, and e\~ne powers remove the fixed loss in its exponent.
Neither sharp weights for $V_n$ nor dimension bounds uniform in $n$
are required. The retained foundations are compactly supported
$\ell$-adic cohomology and finiteness, Artin vanishing, purity and
localization, K\"unneth, generic and proper-support base change,
Verdier and Poincar\'e duality, the trace formula, and the final
rational-series and integrality arguments. General-hyperplane
concentration remains a weak-Lefschetz-type input. Frobenius and
finite-extension descent remain essential, and Cartesian-power
amplification is a shared classical device
\cite[Section~7.3]{Deligne}.

\end{document}